\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}

\author{Andres Aguilera\\[2pt]{\small Independent Researcher \quad $\cdot$ \quad \href{https://orcid.org/0009-0006-3160-0684}{ORCID 0009-0006-3160-0684}}}
\date{}
\hypersetup{pdfauthor={Andres Aguilera}}
\newcommand{\HH}{\mathcal H}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\db}{d_{\rm B}}

\title{Equivalence of Frankl's conjecture with arbitrary decreasing weights on proper sets}
\begin{document}
\maketitle
\begin{abstract}
Let a finite intersection-closed family contain the empty set and the full ground set. Give its other members arbitrary nonnegative weights decreasing under inclusion. We prove that the assertion that some point belongs to at most half the total weight is equivalent to Frankl's conjecture in all finite dimensions. Assuming the conjecture, equality with positive total weight is possible only for a block cube with constant weights. The proof uses a cardinality inequality for pairwise intersections of families, a restriction on words and an estimate for integer changes in the sizes of two slices. The general conjecture remains open.
\end{abstract}

\section{The two statements}

Throughout, $I$ is finite and nonempty. We call the members of a family
its rows. A \emph{block cube} consists of all unions of blocks of a
partition of $I$, including the empty union. Write $\D^\circ$ for
$\D\setminus\{\varnothing,I\}$. A decreasing weight satisfies
$W(X)\ge W(Y)$ whenever $X\subseteq Y$ in its domain.

\begin{theorem}\label{main}
The following universal statements are equivalent.
\begin{description}
\item[(F)] Every union-closed family with union $I$ has a point in at
least half its rows.
\item[(W)] If $\D\subseteq 2^I$ is intersection-closed and contains
$\varnothing,I$, then for each decreasing $W:\D^\circ\to[0,\infty)$
there exists $i\in I$ such that
\[
       \sum_{X\in\D^\circ} W(X)(2\one_{i\in X}-1)\le 0.
\]
\end{description}
Assume \textup{(F)}. If $W$ has positive total weight and every point
has at least half the weight, then $\D$ is a block cube and $W$ is
constant and positive on $\D^\circ$.
\end{theorem}

For the easy implication, complement the rows of a union-closed family
in $I$. The resulting family contains $\varnothing$. Adjoin $I$ if
missing and apply (W) with unit weights. The two endpoints cancel in
the signed sum. Removing an added $I$ can only decrease that sum.
Complementing back gives (F).

The uniform equality problem is related to Poonen's strict form
\cite{P}. Long \cite{L} and Aguilera \cite{A} derive uniform rigidity
from (F). Weighted versions on the entire family were discussed by
Gowers and Fritz \cite{G} and studied in \cite{A}. Here the endpoints
are excluded from the monotonicity constraints. In particular, if the
proper rows carry unequal weights, extending them to a decreasing
weight with equal endpoint values is impossible. There is no bound
on the number of distinct weights in Theorem~\ref{main}.

Our proof starts with a product construction based on \cite{A}. The
key is to control the size of a family of intersections when the two
inputs come from different slices of nested families. A restriction on
the number of copies of $I$ in a word gives a quantitative saving.
Sections~\ref{curv} and~\ref{inc} compare this saving with the change in
slice proportions. All logarithms are natural unless indicated otherwise.

\section{An inequality for pairs of families}

For nonempty intersection-closed families on a common ground set put
\[
 q_i(\A)=\frac{|\{X\in\A:i\in X\}|}{|\A|},\qquad
 \A\wedge\B=\{X\cap Y:X\in\A,\ Y\in\B\}.
\]
Each output is counted once. Neither endpoint is required in these
families. The operation is associative and $\A\wedge\A=\A$.
\begin{lemma}\label{pairs}
Assume \textup{(F)}. Let $\A,\B$ be independent with the same law on
such families. If $\E q_i(\A)\ge1/2$ for every $i$, then
\[
                 \E\ln|\A\wedge\B|\ \ge\ \E\ln|\A|.
\]
\end{lemma}
\begin{proof}
Suppose this fails. Mix in a sufficiently small positive mass at
$\{I\}$ to make all marginal inequalities strict, then approximate by
rational probabilities, preserving strictness. Use binary logarithms
in this proof and put
$\delta=\E\log_2|\A|-\E\log_2|\A\wedge\B|>0$ for the resulting law.
Represent it by a list $A_1,\ldots,A_M$ with repetitions. We may
multiply $M$ by any positive integer.

Use a separate copy of $I$ for every permutation $\sigma$ of $[M]$.
In product $r$ the factor at $\sigma$ is $A_{\sigma(r)}$.
The log size of the meet of any $k$ distinct products divided by $M!$
equals the mean $F_k$ of the log size of the meet of $k$ list entries
sampled without replacement. Indeed, choices in different factors are
independent and all ordered samples occur equally often. For $d=|I|$,
\[
  0\le F_k\le d,\qquad F_1=\E\log_2|\A|,\qquad
  F_1-F_2=\frac{M}{M-1}\delta.
\]
The last formula follows by separating the event of identical indices
in sampling with replacement.

To control larger meets take another list, now on one bit, with
$z=\lfloor M/3\rfloor$ entries forcing zero, $a=z+1$ forcing one and
$c=M-z-a$ leaving the bit free. Permute this list in the same way
on $M!$ new coordinates. Each coordinate has mean frequency
$(a+c/2)/M=1/2+1/(2M)$. A meet leaves the bit free exactly when
no zero is forced and some entry is free. Its normalized log size is
\[
 L_k=\frac{\binom{a+c}k-\binom ak}{\binom Mk},\qquad
 L_1=\frac cM,\qquad L_2-L_1=\frac{c}{M(M-1)} .
\]
For $k\ge3$ we have $L_k\le((a+c)/M)^3$. Since $1/3-8/27>1/54$,
we have $L_1-L_k>1/54$ uniformly for these $k$ once $M$ is large.
Append $h=54(d+1)$ disjoint copies of the extra coordinates to each
product and choose $M$ large enough also to have $hc/(M(M-1))<\delta$.
Thus $F_1+hL_1>F_k+hL_k$ for all $k\ge2$.

The resulting products $P_r$ have a common size $K>1$, and the largest
size $R$ of a meet of two or more distinct products satisfies $R<K$.
Fix $M$. Take the union of the Cartesian powers $P_r^\ell$, close
under intersection and add the empty row. Before that last addition
the closure is exactly
\[
       \bigcup_{\varnothing\ne J\subseteq[M]}
          \left(\bigwedge_{r\in J}P_r\right)^\ell ,
\]
since factors allow independent choices and each $P_r$ is
intersection-closed. Overlaps of two powers lie in their meet.
Hence the total size differs from $MK^\ell$ by at most
$1+(2^M+\binom M2)R^\ell$, and the same error bound applies to each
point count computed with multiplicities. Every point frequency
therefore approaches its list average uniformly as $\ell$ grows.
Those averages have a fixed positive margin above $1/2$. For large
finite $\ell$, complementing gives a counterexample to (F).
\end{proof}

\section{Nested levels and a cut}\label{cut}

Assume (F) from now on. Suppose $W$ is nonzero and every point has
at least half its weight. Take all distinct nonempty superlevel sets
$J_s$ of $W$ at positive attained values, ordered by increasing
inclusion. They are ideals in $\D^\circ$, meaning lower sets for
inclusion there. Each $D_s=J_s\cup\{\varnothing,I\}$ is closed under
intersection and has size $n_s\ge3$. Set
\[
       p_{i,s}=q_i(D_s),\qquad x_{i,s}=2p_{i,s}-1 .
\]
Writing $W$ as a positive linear combination of the indicators of
$J_s$ and multiplying each coefficient by $n_s$ gives, after
normalization, a mixture with all mean $x_{i,s}\ge0$. This uses the
cancellation of the endpoints. Strict inequalities persist if $W$
violates (W).

Maximize the smallest mean over all mixtures of these levels and call
the value $b\ge0$. By finite minimax take an optimal mixture and dual
probabilities $w_i$ on points. Represent its positive masses by
consecutive intervals in $[0,1]$ in the nested order, reusing $s$ for
the interval parameter. Complementary slackness gives
\begin{equation}\label{game}
 \int x_{i,s}\,ds\ge b,\qquad
 \int x_{i,s}\,ds=b\ \text{if }w_i>0,\qquad
 \sum_i w_i x_{i,s}=b\ \text{on every used level}.
\end{equation}
Indeed, each level has dual average at most $b$ and the overall
average is $b$. All single integrals below are over $[0,1]$. The
triangle $s<t$ includes points of the same interval.

Fix a point $i$ and suppress it in subscripts. Cut $D_s$ according to
absence or presence of $i$, retaining the fixed coordinate. Choose
the two slices with their natural probabilities $1-p_s,p_s$. This
preserves the original marginals of every point. For $s<t$ write
\[
 \begin{gathered}
 n=n_s=u+v,\quad m=n_t=u+k+v+j,\quad
 p=v/n,\quad q=(v+j)/m,\\
 x=2p-1,\qquad y=2q-1,\qquad L=\ln(m/n).
 \end{gathered}
\]
Here $u,v$ are the earlier zero and one slice sizes, respectively,
and $k,j$ their nonnegative integer increments. Both sizes are positive.
Let $h(p)=-p\ln p-(1-p)\ln(1-p)$ and let
$\db(a\Vert r)=a\ln(a/r)+(1-a)\ln((1-a)/(1-r))$
denote Bernoulli relative entropy, with endpoint values by limits.
Define
\begin{align*}
 g_1&=\ln(1+j/v)-v^{-1}\ln(1+j),\\
 g_0&=\begin{cases}
 \db(1/v\Vert k/(u+k))&\text{if }k(v-1)>u,\\
 0&\text{otherwise},
 \end{cases}
 &g&=qg_1+(1-q)g_0 .
\end{align*}
Both gains are nonnegative. Put
$c(x)=[p\ln p-(1-p)\ln(1-p)]/x$ with $c(0)=1-\ln2$, and define
\[
 \Gamma_i=2\int_{s<t}
 \left\{\frac{x}{2}[c(x)-L+h(q)]+p g\right\}\,ds\,dt.
\]
\begin{lemma}\label{upper}
For every cut point $i$,
\begin{equation}\label{neg}
       2\Gamma_i+2b\int [\ln n_s-h(p_s)]\,ds\le0 .
\end{equation}
\end{lemma}
\begin{proof}
Use words of length $\ell$ on a slice, interpreted as sets on $\ell$
disjoint copies of $I$. In a zero slice take all words. In a one slice
of size $v$ allow at most a fraction $1/v+\ell^{-1/4}$ of symbols
equal to $I$. These families are intersection-closed, since taking
intersections can only remove top symbols. Chebyshev's inequality
for independent uniform symbols bounds the excluded fraction by
$1/(4\sqrt\ell)$. Thus each position has asymptotically uniform
symbol law and the log size per position tends to the log slice size.
The mean of these limits at level $s$ is $a_s=\ln n_s-h(p_s)$.

For two word families consider the log size per position of their
meet. If the earlier slice is zero, every output symbol belongs to
that earlier slice, by the ideal property, giving the bound $\ln u$.
If it is one, the output lies in the later slice specified by the
later bit. Using only these bounds, the mean of half the two input
log sizes minus the output log size, per position in the limit,
is bounded below by
\begin{equation}\label{base}
 \tfrac12(a_s+a_t)-(1-p)\ln u-p a_t
     =\tfrac{x}{2}[c(x)-L+h(q)].
\end{equation}

There is an additional saving when the earlier bit is one. Except
where the earlier symbol is $I$, the output is an earlier non-top
row. For a uniform word in the meet, at a uniform random position
the probability of falling outside these rows is at most
$1/v+\ell^{-1/4}$. The log size per position is at most the entropy
of this symbol by subadditivity and concavity. With $A$ inside and
$B$ outside symbols and outside mass $r$, this entropy is at most
$h(r)+(1-r)\ln A+r\ln B$, maximized at $r=B/(A+B)$.
For later bit one the group sizes are $v-1,j+1$. The maximizing
fraction is at least $1/v$, so the limiting upper bound is
$\ln v+v^{-1}\ln(1+j)$. This saves $g_1$ from $\ln(v+j)$.
For later bit zero the sizes are $u,k$ and the same calculation
saves $g_0$ from $\ln(u+k)$. When $v=1$ both savings vanish, and
when $k=0$ the zero slice needs no refinement. Thus the lower bound
in \eqref{base} increases by $p g$.

Choose word families by the cut mixture and add unnormalized mass
$b$ at the singleton family of the empty word. All limiting signed
marginals are nonnegative by \eqref{game}. For fixed $\eta>0$ add also
mass $\eta$ at the singleton family of the full word. After
normalization all marginals exceed $1/2$ for large $\ell$, uniformly
by position symmetry and finiteness. Apply Lemma~\ref{pairs} to the
mean half-sum of input log sizes minus the log size of the meet.
Multiply by the square of the total mass and divide by $\ell$.
The terms involving the full word are $O(\eta)$ for $0<\eta<1$.
Pairs involving just one empty word family and one cut family
contribute $b\int a_s\,ds$ in the limit, counting both orders.
For two cut families the lower limit is at least $\Gamma_i$ by the
bounds above and symmetry. Letting $\ell\to\infty$ and then
$\eta\downarrow0$ proves \eqref{neg}.
\end{proof}

\section{A curvature identity}\label{curv}

For $-1<x<1$ put
\[
 C(x)=1-\ln2-c(x),\quad H(x)=\ln2-h((1+x)/2),\quad
 S=C+H,\quad D=H-C .
\]
Expanding the logarithms gives
\begin{align}
 S(x)&=\sum_{r\ge1}\frac{2x^{2r}}{4r^2-1},&
 D(x)&=\sum_{r\ge1}\frac{x^{2r}}{r(4r^2-1)},\label{series}\\
 xD'(x)&=S(x),&
 D''(x)&=2\sum_{r\ge0}\frac{x^{2r}}{2r+3}
        \le \frac{2}{3(1-x^2)}=\tfrac23 H''(x).\label{second}
\end{align}
In particular $0\le S(x)<1$ by telescoping the coefficients.
Taylor's formula with integral remainder yields
\begin{equation}\label{breg}
 0\le B_D(y,x):=D(y)-D(x)-D'(x)(y-x)
            \le \tfrac23\db(q\Vert p),
\end{equation}
since the corresponding remainder for $H$ is $\db(q\Vert p)$.
Now
\[
 2x[C(x)+H(y)]-xS(y)-yS(x)
      =(x-y)S(x)+x[D(y)-D(x)]=xB_D(y,x).
\]
Integrating over $s<t$ and combining the two orders in the product
of integrals gives, for $w_i>0$,
\begin{equation}\label{lower}
 2\Gamma_i=b\int [1-S(x_s)]\,ds+
       \int_{s<t}\big[x-y-2xL+R_i\big]\,ds\,dt,\qquad
 R_i=4p g-x B_D(y,x).
\end{equation}
Here we used $c(x)+h(q)=1-C(x)-H(y)$ and
$\int x_s\,ds=b$. In particular the linear term $x-y$ accounts for
the difference between $2x$ and $x+y$ on the triangle.

\section{Integer increments}\label{inc}

\begin{lemma}\label{integer}
For every pair of used levels, $\sum_i w_i R_i\ge0$.
If $b=0$, $m>n$ and equality holds, then $(n,m)=(3,4)$.
\end{lemma}
\begin{proof}
Fix $i$ and write $R=R_i$. For $x\le0$ we have $R\ge0$.
For $x>0$ we have $v>u\ge1$. Set
\[
 K(z,a)=z\ln(z/a)+a-z\ge0,\qquad
 \alpha=\frac{v-u}{6v}<\frac16 .
\]
Since $m\db(q\Vert p)=K(v+j,v)+K(u+k,u)-K(m,n)$,
\eqref{breg} gives
\begin{equation}\label{budget}
 \frac{mR}{4p}\ge
 \underbrace{(v+j)g_1-\alpha K(v+j,v)}_{T_1}
 +\underbrace{(u+k)g_0-\alpha K(u+k,u)}_{T_0}
 +\alpha K(m,n).
\end{equation}

\paragraph{The one slice.}
For integer $v\ge2$ and real $r\ge1$ we use
\begin{equation}\label{av}
 \ln(1+r/v)-v^{-1}\ln(1+r)\ge a_v\ln(1+r/v),
 \qquad a_2=\tfrac18,\quad a_v=\tfrac16\quad(v\ge3).
\end{equation}
The ratio $\ln(1+r)/[v\ln(1+r/v)]$ decreases with $r$, since the
ratio of derivatives $(v+r)/(v(1+r))$ decreases and both logarithms
vanish at zero. It also decreases with $v$ since $v\ln(1+r/v)$
increases. At $r=1$ the checks for $v=2,3$ reduce to
$3^7\ge2^{11}$ and $4^4\ge3^5$, respectively.
As $\alpha\le a_v$ and $(v+j)\ln(1+j/v)\ge j$, this gives
\[
 T_1\ge (a_v-\alpha)(v+j)\ln(1+j/v)+\alpha j\ge a_v j
\]
for $j\ge1$, and $T_1=0$ for $j=0$.

\paragraph{The zero slice.}
If $k=0$ then $T_0=0$. If $k\ge2$ set $r=k(v-1)/u-1\ge1$.
Substitution in the Bernoulli divergence gives
\[
 g_0=\ln(1+r/v)-v^{-1}\ln(1+r)
     \ge a_v\big[\ln(1+k/u)-\ln(v/(v-1))\big].
\]
For $v\ge3$ we have
\[
 \frac{k}{u+k}\ge\frac{2}{v+1}\ge\frac1{v-1}
 \ge\ln\frac{v}{v-1}.
\]
Thus $(u+k)g_0\ge a_v K(u+k,u)$ and $T_0\ge0$.
For $v=2$ we have $u=1$ and $\alpha=1/12$.
Here $T_0\ge0$ follows from the same bound on $g_0$ and
\[
 \ln2\le\tfrac13\ln(1+k)+\tfrac23\,k/(1+k).
\]
The right side increases, and at $k=2$ the inequality follows from
$\ln(8/3)<4/3$, for instance by expanding $\exp(4/3)$.

It remains to consider $k=1$. The trapezoid bound for the integral
of $1/t$ on $[u,u+1]$ gives $K(u+1,u)\le1/(2u)$.
For $v\ge u+2$, the second derivative of $\db(t\Vert1/(u+1))$
on $[1/v,1/(u+1)]$ is at least $u+1$. Hence
\[
 g_0\ge\frac{(v-u-1)^2}{2v^2(u+1)}
 \ge\frac{v-u}{12vu(u+1)}
 \ge\alpha\,\frac{K(u+1,u)}{u+1}.
\]
For the middle inequality put $d=v-u\ge2$ and use
$6u(d-1)^2\ge u(d+d^2)\ge vd$.
For $v=u+1$ the loss is at most $1/(12vu)$, covered by $T_1$
whenever $j\ge1$. Consequently for $x>0$ and $m>n$ we have
$R>0$ by the last term of \eqref{budget}, except possibly when
\begin{equation}\label{except}
                  v=u+1,\qquad k=1,\qquad j=0 .
\end{equation}

\paragraph{One new row.}
In \eqref{except} we have $m=n+1$, $x=1/n$, $y=0$ and $R=-e_n$,
where by \eqref{second} and Taylor's formula
\[
         0<e_n=\frac1n B_D(0,1/n)<\frac{1}{3n(n^2-1)} .
\]
Every point in the unique added row has $j=1$, $k=0$ for its own
cut. We show that its $R$ is at least $e_n$, strictly so if $n>3$.
For $x>0$ use \eqref{budget} and $T_1\ge a_v$. For $x\le0$ and
$v\ge2$ use $R\ge4p g$ and $(v+1)g_1\ge a_v$ by \eqref{av}.
In both cases
\[
        R\ge\frac{4p a_v}{n+1}\ge\frac1{n(n+1)}>e_n .
\]
For $v=1$ we have $x=-(n-2)/n$, $y=-(n-3)/(n+1)$.
Thus $|x|\ge1/n$ and $y-x=2(n-1)/(n(n+1))\ge1/n$.
Since $D''$ is even and increases with absolute value, we obtain
\[
 B_D(y,x)\ge\int_0^{1/n}(1/n-t)D''(x+t)\,dt
 \ge\int_0^{1/n}(1/n-t)D''(1/n-t)\,dt=B_D(0,1/n).
\]
Multiply by $|x|$, which exceeds $1/n$ if $n>3$.

By \eqref{game}, the $w$-mass of the new row is
$m(1+b)/2-n(1+b)/2=(1+b)/2$. Its points therefore compensate
all possible losses outside it. This proves nonnegativity and the
claimed equality restriction when an exceptional point has positive
dual weight.

Finally suppose $b=0$, $m>n$ and no exceptional point has positive
dual weight. For equality all positively weighted points must have
$x\le0$ by strictness in \eqref{budget}. Their mean is zero, so
each has $x=0$, hence $v=u\ge2$. Some such point has $j>0$
since $\sum_i w_i j_i=(m-n)/2$, where $j_i$ is its one slice
increment. For this point $g_1>0$ by \eqref{av}, a contradiction.
\end{proof}

\section{Conclusion and the equality case}

Average \eqref{lower} over $i$ with weights $w_i$. By \eqref{game}
the mean of $x-y$ is zero and that of $-2xL$ is $-2bL$.
Lemma~\ref{integer} and $S<1$ imply
\[
  2\sum_i w_i\Gamma_i\ge -2b\int_{s<t}\ln(n_t/n_s)\,ds\,dt.
\]
But $n_s\ge3$, so the last integral is at most
$\int t\ln(n_t/3)\,dt\le\int\ln(n_t/3)\,dt$.
Combining with \eqref{neg} and $h\le\ln2$ yields
$0\ge2b\ln(3/2)$. Thus $b=0$, proving (W).

The original mixture from $W$ is now optimal, so use it in
\eqref{game}, retaining all levels. By \eqref{neg} and \eqref{lower},
the nonnegative quantities $\sum_i w_i R_i$ integrate to zero.
Each pair of used levels occurs on a region of positive area, so
each has equality. If there are distinct levels, Lemma~\ref{integer}
forces exactly two, of sizes three and four. A point omitted by the
only proper row of the first has frequency $1/3$ there and at most
$1/2$ in the second, contradicting its mean frequency. There is
therefore a single level.

We recall the uniform rigidity argument in a form that follows
directly from Lemma~\ref{pairs}. This is the uniform conclusion
of \cite{A,L} after complementation and identification of equal
columns.
\begin{lemma}\label{rigid}
Under \textup{(F)}, an intersection-closed family $\HH$ containing
$\varnothing$ with all frequencies at least $1/2$ is a block cube.
\end{lemma}
\begin{proof}
For a point with zero and one slice sizes $a,b'$ choose those
slices with probabilities $1-p,p$, where $p=b'/(a+b')$.
The mixture preserves all frequencies. A meet lies in the zero
slice whenever either choice is zero. Lemma~\ref{pairs} gives
\[
   (1-p)\ln a+p\ln b'\le(1-p^2)\ln a+p^2\ln b'.
\]
Since $a>0$, this implies $b'\le a$, so all frequencies equal $1/2$.

For distinct points $i,j$ write $N=|\HH|$ and let $r$ be the
fraction of rows omitting both. It equals the fraction containing
both. Choose uniformly among the four slices obtained by fixing one
of the two points to one of the two bits. Again the mean frequencies
are unchanged. For two choices fixing the same point the meet has
size at most $N/2$. For different points the upper bounds with two,
one and zero fixed zeros are $rN,N/2,N$, respectively. Thus
\[
 \ln(N/2)\le \E\ln|\A\wedge\B|
       \le \ln(N/2)+\tfrac18\ln(4r).
\]
Consequently $r\ge1/4$ and the point indicators have nonnegative
covariance.

Identify identical incidence columns. This preserves row counts and
intersection closure. In the resulting family the intersection of
all rows containing $i$ is $\{i\}$, since containment between columns
of equal size would mean equality. Hence every singleton occurs.
We prove fullness by induction on the number of remaining points,
the one-point case being immediate. Delete $i$ from the one slice.
It contains the empty row and its remaining frequencies are at least
$1/2$ by nonnegative covariance. By the first part they equal $1/2$,
so the zero slice has the same frequencies. That slice contains the
empty row and all remaining singletons, so it is separating and is
a full cube by induction. The one slice has the same size, hence is
full too. Restoring identical columns gives the block cube.
\end{proof}

Apply Lemma~\ref{rigid} to the single level. It has at least two
blocks since it has at least three rows. Each block is a proper row
in the support of $W$. Its intersection with any row of $\D$ is
empty or the whole block, since a nonempty intersection belongs to
the support by downward closure and is a union of blocks.
Thus all rows already belong to this level. The single positive
weight value occurs on all proper rows. Conversely a constant positive
weight on the proper rows of a block cube with at least two blocks
gives equality by complementation. This proves Theorem~\ref{main}.

\begin{corollary}
Assume \textup{(F)}. For every $\D$ as in \textup{(W)} that is not
a block cube there exists a probability vector $w$ on $I$ such that
simultaneously for all nonempty ideals $J$ in $\D^\circ$,
\[
                 \sum_{X\in J}\sum_{i\in X}w_i<|J|/2 .
\]
\end{corollary}
\begin{proof}
Play the finite game of uniform laws on those ideals against points,
with payoff the probability of containing the chosen point. A mixture
of the laws is a decreasing weight of total mass one. By the equality
case just proved no mixture reaches $1/2$ at every point. Compactness
and minimax give the asserted single probability vector.
\end{proof}

\paragraph{Acknowledgment and license.}
OpenAI Codex assisted with the mathematical arguments, checks and writing.
The text was generated primarily with AI. The author takes responsibility
for the paper. This work is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}